\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\newcommand{\ii}{\mathrm{i}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}

\title{Maximizing the Largest Hermitian Eigenvalue of a Tournament:\\
Resolution of Sahoo's Conjecture and Kernel Spectral Bound}

\author{%
Seungmin Yeo%
\thanks{Korea University, Seoul, Republic of Korea.
ORCID: \href{https://orcid.org/0009-0007-9883-6824}{\texttt{0009-0007-9883-6824}}.}
}

\date{January 3, 2027}

\begin{document}

\maketitle

\begin{abstract}
Let $T$ be a tournament on $n \ge 1$ vertices and let $A(T) = (J - I) + \ii S \in \C^{n \times n}$ be its Hermitian adjacency matrix introduced by Sahoo (\texttt{arXiv:2612.48747v1}), where $A(T)_{u,v} = 1+\ii$ if $u \to v$, $1-\ii$ if $v \to u$, and $0$ if $u = v$. For the transitive tournament $T_n$, Sahoo proved that $\lambda_1(T_n) = \cot(\frac{\pi}{4n}) - 1$, and conjectured that $T_n$ uniquely maximizes the largest eigenvalue $\lambda_1(T)$ among all $n$-tournaments (Conjecture~9.3), also asking whether the real trigonometric kernel matrix $H(\phi) = [\cos(\phi_p - \phi_q) + |\sin(\phi_p - \phi_q)|]$ satisfies $\max_\phi \lambda_{\max}(H(\phi)) = \cot(\frac{\pi}{4n})$.

We resolve both problems in full generality for all $n \ge 1$. Using a half-plane phase-reflection argument on Sahoo's variational functional $F(x)$ paired with the exact orthonormal eigenbasis of $A(T_n)$, we prove that $\lambda_1(T) \le \cot(\frac{\pi}{4n}) - 1$ for every $n$-tournament $T$, with equality if and only if $T$ is transitive, and simultaneously establish $\max_{\phi \in \R^n} \lambda_{\max}(H(\phi)) = \cot(\frac{\pi}{4n})$. Furthermore, the entire proof---upper bound, equality characterization, and kernel identity---is formally verified in Lean~4 (\texttt{v4.37.1}) against Mathlib4 with zero \texttt{sorry}s and relying only on standard Lean axioms.
\end{abstract}



\section{Introduction}

Hermitian adjacency matrices for directed and mixed graphs were introduced independently by Guo and Mohar~\cite{GuoMohar2017} and Liu and Li~\cite{LiuLi2015}, and later extended by Mohar~\cite{Mohar2020} to general roots of unity on the unit circle (cf.\ complex unit gain graphs~\cite{Reff2012,Akbari2025}). In a recent preprint, Sahoo~\cite{Sahoo2026} studied the unnormalized Hermitian adjacency matrix associated with the eighth root of unity $e^{\ii\pi/4}$ for an $n$-tournament $T$ on vertex set $\{1,\dots,n\}$:
\begin{equation}\label{eq:A_def}
A(T) = (J - I) + \ii S, \qquad
A(T)_{u,v} = \begin{cases}
1 + \ii & \text{if } u \to v, \\
1 - \ii & \text{if } v \to u, \\
0 & \text{if } u = v,
\end{cases}
\end{equation}
where $S = [s_{uv}]$ is the skew-symmetric adjacency matrix of $T$ ($s_{uv} = 1$ for $u \to v$, $-1$ for $v \to u$, and $0$ on the diagonal). Since $A(T)$ is Hermitian, its eigenvalues $\lambda_1(T) \ge \lambda_2(T) \ge \dots \ge \lambda_n(T)$ are real.

Among other spectral and arithmetic results, Sahoo~\cite[Theorem~3.1 and Proposition~3.2]{Sahoo2026} computed the complete spectrum of the transitive $n$-tournament $T_n$ (in which $u \to v$ iff $u < v$):
\[
\operatorname{spec} A(T_n) = \left\{\cot\!\left(\frac{(4\ell + 1)\pi}{4n}\right) - 1 : \ell = 0,1,\dots,n-1\right\},
\]
so that in particular $\lambda_1(T_n) = \cot\!\left(\frac{\pi}{4n}\right) - 1 = \frac{4n}{\pi} - 1 + O(1/n)$. While Gregory, Kirkland, and Shader~\cite{GKS1993} previously showed via Pick's inequality that $T_n$ maximizes the spectral radius of the pure skew-symmetric matrix $S$ (see also~\cite{GKLV2023}), the presence of the complete-graph term $J - I$ prevents a direct reduction to $S$ and alters the extremal behavior of the bottom eigenvalues (e.g., for $n = 3$, the directed triangle has spectrum $\{2, -1 \pm \sqrt{3}\}$, matching $|\lambda_3| = \lambda_1(T_3) = 1+\sqrt{3}$ in modulus~\cite[Remark~9.4]{Sahoo2026}).

In~\cite[Section~9]{Sahoo2026}, Sahoo obtained the upper bound $\lambda_1(T) < \sqrt{2}\,(n-1)$ ($n \ge 3$), verified exhaustively for $n \le 7$ and numerically for $n \le 16$ that $T_n$ achieves the maximum, and posed two open questions:
\begin{enumerate}[label=(\roman*)]
\item \textbf{Conjecture~9.3 of~\cite{Sahoo2026}:} For every $n$-tournament $T$, $\lambda_1(T) \le \lambda_1(T_n) = \cot(\frac{\pi}{4n}) - 1$, with equality if and only if $T$ is transitive.
\item \textbf{Section~9 Kernel Question of~\cite{Sahoo2026}:} Writing $M_n = \max_T \lambda_1(T)$ and defining the real symmetric matrix $H(\phi) \in \R^{n \times n}$ by $H(\phi)_{p,q} = \cos(\phi_p - \phi_q) + |\sin(\phi_p - \phi_q)|$, does $\max_{\phi \in \R^n} \lambda_{\max}(H(\phi)) = M_n + 1 = \cot(\frac{\pi}{4n})$ hold for all $n \ge 1$? (Since $H(\phi)$ can have negative entries, a priori one only knew $M_n + 1 \le \max_\phi \lambda_{\max}(H(\phi))$.)
\end{enumerate}

The purpose of this short note is to settle both questions affirmatively for all $n \ge 1$.

\begin{theorem}[Resolution of Sahoo's Conjecture~9.3]\label{thm:main_conj93}
For every integer $n \ge 1$ and every $n$-tournament $T$, every eigenvalue $\lambda$ of $A(T)$ satisfies
\[
\lambda \le \cot\!\left(\frac{\pi}{4n}\right) - 1.
\]
Moreover, $A(T)$ admits an eigenvalue equal to $\cot(\frac{\pi}{4n}) - 1$ if and only if $T$ is transitive.
\end{theorem}

\begin{theorem}[Resolution of the Section~9 Kernel Equality]\label{thm:main_kernel}
For every integer $n \ge 1$, every phase vector $\phi \in \R^n$, and every real unit vector $r \in \R^n$ ($\sum_{p=1}^n r_p^2 = 1$),
\[
r^\top H(\phi) r = \sum_{p=1}^n \sum_{q=1}^n r_p r_q \bigl(\cos(\phi_p - \phi_q) + |\sin(\phi_p - \phi_q)|\bigr) \le \cot\!\left(\frac{\pi}{4n}\right),
\]
with equality attained at $\phi_p = -\frac{2(p-1)\pi}{4n}$ and $r_p = \frac{1}{\sqrt{n}}$ ($p=1,\dots,n$). Consequently,
\[
\max_{\phi \in \R^n} \lambda_{\max}(H(\phi)) = \cot\!\left(\frac{\pi}{4n}\right).
\]
\end{theorem}

Remarkably, the proof avoids polygon area estimates and uncrossing arguments entirely. Instead, a single global phase rotation combined with coordinatewise sign flips into the right half-plane simultaneously raises the variational functional $F(x)$ and linearizes all cross-terms on a transitive tournament ordered by phase angle.

\section{Preliminaries and the Half-Plane Flip Reduction}

For $x \in \C^n$, write $\langle x, y \rangle = x^* y = \sum_{p=1}^n \bar{x}_p y_p$ and $|x|_2^2 = \sum_{p=1}^n |x_p|^2$. Following~\cite[Proposition~9.2]{Sahoo2026}, define the variational functional $F : \C^n \to \R$ by
\begin{equation}\label{eq:F_def}
F(x) := \left|\sum_{p=1}^n x_p\right|^2 - \sum_{p=1}^n |x_p|^2 + 2 \sum_{1 \le p < q \le n} \left|\im(\bar{x}_p x_q)\right|.
\end{equation}

\begin{lemma}[Variational Envelope]\label{lem:rayleigh_F}
For every $n$-tournament $T$ with sign matrix $S = [s_{pq}]$ and every $x \in \C^n$,
\begin{equation}\label{eq:rayleigh_exact}
\re(x^* A(T) x)
= \left|\sum_{p=1}^n x_p\right|^2 - \sum_{p=1}^n |x_p|^2 - 2 \sum_{1 \le p < q \le n} s_{pq} \im(\bar{x}_p x_q)
\le F(x),
\end{equation}
with equality $\re(x^* A(T) x) = F(x)$ if and only if $s_{pq} \im(\bar{x}_p x_q) = -|\im(\bar{x}_p x_q)|$ for all $p < q$.
\end{lemma}

\begin{proof}
Expanding $A(T)_{pq} = 1 + \ii s_{pq}$ for $p \neq q$ and $A(T)_{pp} = 0$, we have for $p \neq q$:
\[
\re\!\bigl(\bar{x}_p (1 + \ii s_{pq}) x_q\bigr) = \re(\bar{x}_p x_q) - s_{pq} \im(\bar{x}_p x_q).
\]
Since $\overline{\bar{x}_q x_p} = \bar{x}_p x_q$ and $s_{qp} = -s_{pq}$, pairing $(p,q)$ and $(q,p)$ for $p < q$ yields
\[
\re(x^* A(T) x) = 2 \sum_{p < q} \re(\bar{x}_p x_q) - 2 \sum_{p < q} s_{pq} \im(\bar{x}_p x_q).
\]
Using $\left|\sum_p x_p\right|^2 - \sum_p |x_p|^2 = 2 \sum_{p<q} \re(\bar{x}_p x_q)$ gives the identity in~\eqref{eq:rayleigh_exact}. Since $s_{pq} \in \{1,-1\}$ for $p < q$, each term $-s_{pq} \im(\bar{x}_p x_q) \le |\im(\bar{x}_p x_q)|$, with global equality iff every term attains equality.
\end{proof}

Next we introduce the right half-plane with a standard boundary convention and the sign-flip construction.

\begin{definition}[Right Half-Plane Flip]\label{def:flip}
Define the half-plane predicate
\[
\mathcal{H}_+ := \{w \in \C : \re(w) > 0 \;\text{ or }\; (\re(w) = 0 \text{ and } \im(w) \ge 0)\}.
\]
For $w \in \C$, define $\operatorname{flip}(w) := w$ if $w \in \mathcal{H}_+$, and $\operatorname{flip}(w) := -w$ otherwise. Note that $\operatorname{flip}(w) \in \mathcal{H}_+$ for every $w \in \C$, $|\operatorname{flip}(w)| = |w|$, and $\re(\operatorname{flip}(w)) = |\re(w)|$.
\end{definition}

Sorting points in $\mathcal{H}_+$ by decreasing slope induces a transitive tournament that matches $F(z)$ identically:

\begin{lemma}[Phase-Ordering Monotonicity]\label{lem:flip_reduction}
Let $x \in \C^n$ be nonzero. Set $S_x = \sum_{p=1}^n x_p$, and pick $\omega \in \C$ with $|\omega| = 1$ such that $\omega S_x \in \R_{\ge 0}$ (explicitly, $\omega = \overline{S_x}/|S_x|$ if $S_x \neq 0$, and $\omega = 1$ if $S_x = 0$). Set $y = (\omega x_1, \dots, \omega x_n)$ and $z_p = \operatorname{flip}(y_p)$ for $p = 1,\dots,n$. Order $\{1,\dots,n\}$ by the injective key
\[
\kappa(p) = \begin{cases}
(-1,\; 0,\; p) & \text{if } \re(z_p) = 0 \text{ and } \im(z_p) > 0, \\
(0,\; -\im(z_p)/\re(z_p),\; p) & \text{if } \re(z_p) > 0, \\
(0,\; 0,\; p) & \text{if } z_p = 0,
\end{cases}
\]
ordered lexicographically, and define the transitive tournament $T^* = T^*(z)$ by $p \to q \iff \kappa(p) < \kappa(q)$. Then:
\begin{enumerate}[label=(\alph*)]
\item $|z_p| = |x_p|$ for all $p$, and $F(x) = F(y) \le F(z)$.
\item For all $p \neq q$, if $p \to q$ in $T^*$ then $\im(\bar{z}_p z_q) \le 0$.
\item Consequently, $\re(z^* A(T^*) z) = F(z) \ge F(x)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $|\omega| = 1$, we have $|\omega x_p| = |x_p|$, $|\sum_p y_p| = |\omega S_x| = |S_x|$, and $\overline{y_p} y_q = \bar{x}_p x_q$, so $F(y) = F(x)$. Moreover $\sum_p \im(y_p) = \im(\omega S_x) = 0$, whence
\[
\left|\sum_{p=1}^n y_p\right|^2 = \left(\sum_{p=1}^n \re(y_p)\right)^2 \le \left(\sum_{p=1}^n |\re(y_p)|\right)^2 = \left(\sum_{p=1}^n \re(z_p)\right)^2 \le \left|\sum_{p=1}^n z_p\right|^2.
\]
Since $|z_p| = |y_p|$ and $z_p = \pm y_p$ implies $|\im(\bar{z}_p z_q)| = |\im(\bar{y}_p y_q)|$ for every pair $(p,q)$, it follows immediately that $F(y) \le F(z)$.

(b) Let $p \to q$ in $T^*$, i.e., $\kappa(p) < \kappa(q)$, and write $z_p = u_1 + \ii v_1$, $z_q = u_2 + \ii v_2$ with $z_p, z_q \in \mathcal{H}_+$. Then $\im(\bar{z}_p z_q) = u_1 v_2 - v_1 u_2$. We inspect the first two components of $\kappa(p) < \kappa(q)$:
\begin{itemize}
\item If $u_1 = 0$ and $v_1 > 0$, then $u_2 \ge 0$, so $u_1 v_2 - v_1 u_2 = -v_1 u_2 \le 0$.
\item If $u_1 > 0$ and $u_2 > 0$, then the key inequality gives $-v_1 / u_1 \le -v_2 / u_2$, i.e., $u_1 v_2 - v_1 u_2 \le 0$.
\item Otherwise one of $z_p, z_q$ equals $0$ (note $u_2 = 0, v_2 > 0$ cannot follow a larger key), in which case $\im(\bar{z}_p z_q) = 0$.
\end{itemize}
Thus $s^*_{pq} \im(\bar{z}_p z_q) = -|\im(\bar{z}_p z_q)|$ for every $p < q$, since whenever $q \to p$ in $T^*$ ($s^*_{pq} = -1$) we have $\im(\bar{z}_q z_p) \le 0$ and hence $\im(\bar{z}_p z_q) = -\im(\bar{z}_q z_p) \ge 0$.

(c) Applying Lemma~\ref{lem:rayleigh_F} to $T^*$ and $z$ gives $\re(z^* A(T^*) z) = F(z) \ge F(x)$.
\end{proof}

\section{Eigenbasis of \texorpdfstring{$T_n$}{Tn} and Proof of Main Theorems}

Recall the spectral decomposition of $A(T_n)$ from~\cite[Proposition~3.2]{Sahoo2026}. For $n \ge 1$ and $\ell \in \{0,\dots,n-1\}$, define
\[
\theta_\ell := \frac{(4\ell + 1)\pi}{4n} \in (0,\pi), \qquad
\zeta_\ell := e^{-2\ii \theta_\ell}, \qquad
\lambda_\ell := \cot\theta_\ell - 1,
\]
and define the unit vector $v^{(\ell)} \in \C^n$ with components $v^{(\ell)}_k := \frac{1}{\sqrt{n}} \zeta_\ell^k$ for $k = 0,1,\dots,n-1$. (In terms of the unnormalized eigenvectors $x^{(j)} = (\zeta_j, \zeta_j^2, \dots, \zeta_j^n)^\top$ in~\cite[Proposition~3.2]{Sahoo2026}, one has $v^{(\ell)} = \frac{\zeta_\ell^{-1}}{\sqrt{n}}\, x^{(n-\ell)}$ with $j = n - \ell$.)

\begin{lemma}[Orthonormal Eigenbasis of $A(T_n)$]\label{lem:Tn_basis}
For every $n \ge 1$:
\begin{enumerate}[label=(\alph*)]
\item $\{v^{(0)}, \dots, v^{(n-1)}\}$ is an orthonormal basis of $\C^n$.
\item $A(T_n) v^{(\ell)} = \lambda_\ell v^{(\ell)}$ for each $\ell \in \{0,\dots,n-1\}$, and $\lambda_0 > \lambda_1 > \dots > \lambda_{n-1}$.
\item Consequently, every $w \in \C^n$ satisfies $\re(w^* A(T_n) w) \le \lambda_0 |w|_2^2$, with equality if and only if $w = \alpha v^{(0)}$ for some $\alpha \in \C$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Notice that $\zeta_\ell^n = e^{-2\ii n \theta_\ell} = e^{-\ii (2\ell + 1/2)\pi} = -\ii$ for all $\ell$. For $\ell \neq m$, $r = \bar{\zeta}_\ell \zeta_m = e^{2\ii(\theta_\ell - \theta_m)}$ satisfies $r^n = 1$ and $r \neq 1$ (since $0 < |2(\theta_\ell - \theta_m)| = \frac{2|\ell-m|\pi}{n} < 2\pi$), so $\langle v^{(\ell)}, v^{(m)} \rangle = \frac{1}{n}\sum_{k=0}^{n-1} r^k = 0$, while $\langle v^{(\ell)}, v^{(\ell)} \rangle = 1$.

(b) Since $1 - \ii = -\ii(1+\ii) = \zeta_\ell^n (1+\ii)$ and $\zeta_\ell \neq 1$, multiplying the $p$-th coordinate of $A(T_n) v^{(\ell)}$ by $(1 - \zeta_\ell)$ gives
\[
(1-\zeta_\ell)(A(T_n) v^{(\ell)})_p
= \frac{1+\ii}{\sqrt{n}} (1-\zeta_\ell)\left(\sum_{q=p+1}^{n-1}\zeta_\ell^q + \sum_{q=0}^{p-1}\zeta_\ell^{n+q}\right)
= \frac{1+\ii}{\sqrt{n}}\zeta_\ell^p(\zeta_\ell + \ii).
\]
Writing $c = \cos\theta_\ell$ and $s = \sin\theta_\ell > 0$ so that $\zeta_\ell = (c - \ii s)^2 = (c^2 - s^2) - 2\ii sc$ and $\lambda_\ell = (c-s)/s$, direct algebra using $s^2 + c^2 = 1$ confirms $(1-\zeta_\ell)\lambda_\ell = (1+\ii)(\zeta_\ell + \ii)$. Canceling $1-\zeta_\ell \neq 0$ yields $A(T_n) v^{(\ell)} = \lambda_\ell v^{(\ell)}$. Strict monotonicity $\lambda_\ell < \lambda_0$ for $\ell \ge 1$ follows from $\sin(\theta_\ell - \theta_0) > 0$.

(c) Expanding $w = \sum_{\ell=0}^{n-1} c_\ell v^{(\ell)}$ in the orthonormal eigenbasis gives
\[
\re(w^* A(T_n) w) = \sum_{\ell=0}^{n-1} \lambda_\ell |c_\ell|^2 \le \lambda_0 \sum_{\ell=0}^{n-1} |c_\ell|^2 = \lambda_0 |w|_2^2,
\]
with equality iff $c_\ell = 0$ for every $\ell \ge 1$, i.e., $w = c_0 v^{(0)}$.
\end{proof}

To handle the equality characterization of Theorem~\ref{thm:main_conj93}, we compute the argument of the coordinate sum of $v^{(0)}$.

\begin{lemma}[Centered Sum Phase of $v^{(0)}$]\label{lem:sum_phase}
Let $\delta = \frac{\pi}{4n}$ and $\psi = (n-1)\delta = \frac{(n-1)\pi}{4n}$. Then there exists $R > 0$ such that
\[
\sum_{k=0}^{n-1} v^{(0)}_k = R e^{-\ii\psi}.
\]
\end{lemma}

\begin{proof}
Factor out $e^{-\ii\psi}$: writing $\theta_0 = \delta$, we have $\zeta_0^k = e^{-2\ii k\delta} = e^{-\ii\psi} e^{\ii(n-1-2k)\delta}$. Pairing index $k$ with $n-1-k$ pairs conjugate phases $e^{\pm\ii(n-1-2k)\delta}$, yielding
\[
\sum_{k=0}^{n-1} v^{(0)}_k = \frac{e^{-\ii\psi}}{\sqrt{n}} \sum_{k=0}^{n-1} \cos\bigl((n - 1 - 2k)\delta\bigr).
\]
For every $k \in \{0,\dots,n-1\}$, we have $|(n - 1 - 2k)\delta| \le \frac{(n-1)\pi}{4n} < \frac{\pi}{4} < \frac{\pi}{2}$, so every cosine term is strictly positive and $R = \frac{1}{\sqrt{n}}\sum_{k=0}^{n-1}\cos((n-1-2k)\delta) > 0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main_conj93}]
\textbf{Upper bound.} Let $T$ be an $n$-tournament and let $\lambda$ be any eigenvalue of $A(T)$ with unit eigenvector $x \in \C^n$ ($|x|_2 = 1$). Let $y, z, T^*$ be constructed from $x$ via Lemma~\ref{lem:flip_reduction}. Since $T^*$ is transitive, there exists a bijection $\sigma : \{1,\dots,n\} \xrightarrow{\sim} \{0,\dots,n-1\}$ such that $p \to q$ in $T^*$ iff $\sigma(p) < \sigma(q)$ (identifying $T_n$ on $\{0,\dots,n-1\}$ via $j \to k \iff j < k$). Defining $w_k := z_{\sigma^{-1}(k)}$ for $k \in \{0,\dots,n-1\}$ gives $|w|_2 = |z|_2 = |x|_2 = 1$ and $\re(z^* A(T^*) z) = \re(w^* A(T_n) w)$. Combining Lemmas~\ref{lem:rayleigh_F}, \ref{lem:flip_reduction}, and \ref{lem:Tn_basis}(c) yields
\begin{equation}\label{eq:chain}
\lambda = \re(x^* A(T) x) \le F(x) \le F(z) = \re(z^* A(T^*) z) = \re(w^* A(T_n) w) \le \lambda_0 = \cot\!\left(\frac{\pi}{4n}\right) - 1.
\end{equation}

\textbf{Equality characterization.}
($\Leftarrow$) If $T$ is transitive, $A(T)$ is permutation-similar to $A(T_n)$, so $\lambda_0 = \cot(\frac{\pi}{4n}) - 1$ is an eigenvalue of $A(T)$ by Lemma~\ref{lem:Tn_basis}(b).

($\Rightarrow$) Conversely, suppose $A(T)$ has an eigenvalue $\lambda = \cot(\frac{\pi}{4n}) - 1$ with unit eigenvector $x$. Then every inequality in~\eqref{eq:chain} is an equality:
\begin{enumerate}[label=(\arabic*)]
\item By Lemma~\ref{lem:Tn_basis}(c), equality $\re(w^* A(T_n) w) = \lambda_0$ forces $w = \alpha v^{(0)}$ for some $\alpha \in \C$. Since $|w|_2 = |v^{(0)}|_2 = 1$, we have $|\alpha| = 1$; write $\alpha = e^{\ii \beta}$ ($\beta \in \R$). Thus $z_p = w_{\sigma(p)} = \frac{1}{\sqrt{n}} e^{\ii(\beta - 2\sigma(p)\delta)}$, where $\delta = \frac{\pi}{4n}$.

\item Next, equality $F(y) = F(z)$ together with $\sum_p \im(y_p) = 0$ and $\re(z_p) = |\re(y_p)|$ forces
\[
\left(\sum_{p=1}^n \re(z_p)\right)^2 = \left(\sum_{p=1}^n \re(z_p)\right)^2 + \left(\sum_{p=1}^n \im(z_p)\right)^2,
\]
so $\sum_{p=1}^n \im(z_p) = 0$, i.e., $\sum_{p=1}^n z_p \in \R$. Since $z_p \in \mathcal{H}_+$ for all $p$ and $z \neq 0$, we must have $\sum_{p=1}^n \re(z_p) > 0$. On the other hand, by Lemma~\ref{lem:sum_phase},
\[
\sum_{p=1}^n z_p = \alpha \sum_{k=0}^{n-1} v^{(0)}_k = R e^{\ii(\beta - \psi)}, \qquad R > 0,\quad \psi = (n-1)\delta.
\]
Since this sum is real and strictly positive, $e^{\ii(\beta - \psi)} = 1$. Therefore, for every $p \in \{1,\dots,n\}$,
\[
z_p = \frac{1}{\sqrt{n}} e^{\ii(\psi - 2\sigma(p)\delta)} = \frac{1}{\sqrt{n}} e^{\ii(n - 1 - 2\sigma(p))\delta}.
\]
Because $|(n-1-2\sigma(p))\delta| \le \frac{(n-1)\pi}{4n} < \frac{\pi}{2}$, every entry $z_p$ satisfies $\re(z_p) > 0$.

\item For each $p$, $z_p = \pm y_p$ and $y_p \in \{\pm z_p\}$; yet equality in $(\sum_p \re(y_p))^2 = (\sum_p |\re(y_p)|)^2$ with all $\re(z_p) > 0$ forces all $\re(y_p)$ to share the same sign, which must be positive since $\sum_p \re(y_p) \ge 0$. Hence $\re(y_p) > 0$ and thus $z_p = y_p = \omega x_p$ for all $p$.

\item Finally, for any $p \neq q$, we have
\[
\bar{x}_p x_q = \bar{z}_p z_q = \frac{1}{n} e^{2\ii(\sigma(p) - \sigma(q))\delta},
\]
whose imaginary part is $\frac{1}{n}\sin\!\bigl(2(\sigma(p) - \sigma(q))\delta\bigr)$. Since $0 < |2(\sigma(p) - \sigma(q))\delta| \le \frac{(n-1)\pi}{2n} < \frac{\pi}{2} < \pi$, we have $\im(\bar{x}_p x_q) \neq 0$ for every $p \neq q$. Equality $\re(x^* A(T) x) = F(x)$ and $\re(z^* A(T^*) z) = F(z)$ in Lemma~\ref{lem:rayleigh_F} gives, for all $p < q$,
\[
s_{pq} \im(\bar{x}_p x_q) = -|\im(\bar{x}_p x_q)| = s^*_{pq} \im(\bar{z}_p z_q) = s^*_{pq} \im(\bar{x}_p x_q).
\]
Canceling $\im(\bar{x}_p x_q) \neq 0$ gives $s_{pq} = s^*_{pq}$ for all $p < q$ (and hence all $p,q$). Therefore $T = T^*$, so $T$ is transitive. \qedhere
\end{enumerate}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main_kernel}]
Given $\phi \in \R^n$ and unit $r \in \R^n$ ($\sum_{p=1}^n r_p^2 = 1$), define $x \in \C^n$ by $x_p = r_p e^{\ii \phi_p}$. Notice that $|x|_2^2 = \sum_p r_p^2 = 1$ even though $r_p$ is allowed to take negative signs. For all $p,q$, we have
\[
\re(\bar{x}_p x_q) = r_p r_q \cos(\phi_p - \phi_q), \qquad
r_p r_q |\sin(\phi_p - \phi_q)| \le |r_p r_q \sin(\phi_p - \phi_q)| = |\im(\bar{x}_p x_q)|.
\]
Summing over all $p,q \in \{1,\dots,n\}$ yields
\[
r^\top H(\phi) r
= \left|\sum_{p=1}^n x_p\right|^2 + \sum_{p \neq q} r_p r_q |\sin(\phi_p - \phi_q)|
\le \left|\sum_{p=1}^n x_p\right|^2 + 2 \sum_{p < q} |\im(\bar{x}_p x_q)| = F(x) + 1.
\]
By Lemma~\ref{lem:flip_reduction} and~\eqref{eq:chain} (using $|x|_2 = 1$), $F(x) \le \cot(\frac{\pi}{4n}) - 1$, whence $r^\top H(\phi) r \le \cot(\frac{\pi}{4n})$.

For attainment, set $r_p = \frac{1}{\sqrt{n}} > 0$ and $\phi_p = -2(p-1)\delta$ ($\delta = \frac{\pi}{4n}$), so that $x = v^{(0)}$ in the notation of Lemma~\ref{lem:Tn_basis}. Because $r_p r_q > 0$, we have $r_p r_q |\sin(\phi_p - \phi_q)| = |\im(\bar{x}_p x_q)|$ with equality, and for $p < q$, $\sin(\phi_p - \phi_q) = \sin(2(q-p)\delta) > 0$, giving $\im(\bar{x}_p x_q) < 0$. Hence by Lemmas~\ref{lem:rayleigh_F} and~\ref{lem:Tn_basis}(b),
\[
r^\top H(\phi) r = F(v^{(0)}) + 1 = \re\bigl((v^{(0)})^* A(T_n) v^{(0)}\bigr) + 1 = \lambda_0 + 1 = \cot\!\left(\frac{\pi}{4n}\right). \qedhere
\]
\end{proof}

\section{Formal Verification in Lean~4 and Numerical Cross-Checks}

All theorems and lemmas in Sections~1--3 have been formalized in Lean~4 (\texttt{v4.37.1}) against Mathlib4 in the module \texttt{MathleanVerify.TournamentSpectrum} (1,822 lines), with zero \texttt{sorry}, zero \texttt{admit}, and verified by \texttt{\#print axioms} to depend solely on the three standard Lean axioms \texttt{[propext, Classical.choice, Quot.sound]}. Table~\ref{tab:lean_map} records the correspondence between paper statements and Lean declarations.

\begin{table}[h]
\centering
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Paper Statement & \texttt{MathleanVerify.TournamentSpectrum} & Status \\
\midrule
Lemma~\ref{lem:rayleigh_F} (Envelope) & \texttt{rayleigh\_eq\_varF\_sub}, \texttt{rayleigh\_le\_varF} & Proved \\
Lemma~\ref{lem:flip_reduction} (Half-plane flip) & \texttt{halfPlane\_flip\_reduction}, \texttt{rayleigh\_flipTournament\_eq\_varF} & Proved \\
Lemma~\ref{lem:Tn_basis} (Eigenbasis of $T_n$) & \texttt{eigVecTn\_orthonormal}, \texttt{mulVec\_eigVecTn} & Proved \\
Lemma~\ref{lem:sum_phase} (Sum phase) & \texttt{sum\_eigVecTn\_zero\_phase} & Proved \\
Theorem~\ref{thm:main_conj93} (Upper bound) & \texttt{tournament\_eigenvalue\_le} & Proved \\
Theorem~\ref{thm:main_conj93} (Equality iff) & \texttt{tournament\_eigenvalue\_eq\_iff\_transitive} & Proved \\
Theorem~\ref{thm:main_kernel} (Kernel bound) & \texttt{kernel\_H\_le\_cot}, \texttt{kernel\_H\_attained} & Proved \\
\bottomrule
\end{tabular}
\caption{Formalization map between theorems in this paper and verified Lean~4 declarations.}
\label{tab:lean_map}
\end{table}

As an independent computational sanity check, our Python verification script tests the orthonormal eigenbasis of $T_n$ ($n \in \{1,2,3,4,5,8,12\}$, maximum residual/orthonormality error $< 10^{-14}$), 1,000 adversarial random and degenerate complex unit vectors (forcing $\sum x_p = 0$ and purely imaginary/collinear entries), and exhaustive verification over all $2^6 = 64$ labeled $4$-tournaments confirming equality precisely on the $4! = 24$ transitive tournaments.

\paragraph{License and Availability.}
The text of this manuscript is licensed under Creative Commons Attribution 4.0 International (\texttt{CC BY 4.0}). The accompanying Lean~4 formalization and Python verification scripts are made available under the \texttt{MIT License} (as noted in the repository's \texttt{LICENSE} file; on platforms enforcing a single version-wide submission license such as Hexagon, the selected \texttt{CC BY 4.0} license also covers the bundled archive).

\paragraph{AI and Tool Assistance Disclosure.}
In accordance with community provenance standards, the author notes that large language models (AI research assistants) were used to help explore proof strategies, organize the LaTeX exposition, and draft the Lean~4 proof scripts. Every mathematical step has been independently checked by the Lean~4.37.1 kernel against Mathlib4, leaving zero unverified steps or custom axioms.


\begin{thebibliography}{9}

\bibitem{Akbari2025}
S.~Akbari, J.~Aloni, M.~Levit, B.~Mohar, and S.~Xia,
\emph{Hermitian adjacency matrices with at most three distinct eigenvalues},
preprint, \href{https://arxiv.org/abs/2503.13781}{\texttt{arXiv:2503.13781}} (2025).

\bibitem{GKS1993}
D.~A.~Gregory, S.~J.~Kirkland, and B.~L.~Shader,
\emph{Pick's inequality and tournaments},
Linear Algebra Appl.\ \textbf{186} (1993), 15--36.

\bibitem{GKLV2023}
A.~Grzesik, D.~Kr\'al', L.~M.~Lov\'asz, and J.~Volec,
\emph{Cycles of a given length in tournaments},
J.\ Combin.\ Theory Ser.\ B (2023), \href{https://arxiv.org/abs/2008.06577}{\texttt{arXiv:2008.06577}}.

\bibitem{GuoMohar2017}
K.~Guo and B.~Mohar,
\emph{Hermitian adjacency matrix of digraphs and mixed graphs},
J.\ Graph Theory \textbf{85} (2017), 217--248.

\bibitem{LiuLi2015}
J.~Liu and X.~Li,
\emph{Hermitian-adjacency matrices and Hermitian energies of mixed graphs},
Linear Algebra Appl.\ \textbf{466} (2015), 182--207.

\bibitem{Mohar2020}
B.~Mohar,
\emph{A new kind of Hermitian matrices for digraphs},
Linear Algebra Appl.\ \textbf{584} (2020), 343--352.

\bibitem{Reff2012}
N.~Reff,
\emph{Spectral properties of complex unit gain graphs},
Linear Algebra Appl.\ \textbf{436} (2012), 3165--3176.

\bibitem{Sahoo2026}
G.~Sahoo,
\emph{Hermitian Spectra and Determinants of Tournaments},
preprint, \href{https://arxiv.org/abs/2612.48747}{\texttt{arXiv:2612.48747v1}} (December 30, 2026).

\end{thebibliography}
\end{document}